\documentclass[12pt,reqno]{amsart}
\usepackage{amsmath, amsfonts, amssymb, amsthm, hyperref}
\usepackage{bm}
\usepackage{mathrsfs}
\usepackage{microtype}
\usepackage{enumitem,mathtools}
\allowdisplaybreaks[4]
\def\bg{\bigg}
\def\({\bg(}
\def\){\bg)}
\def\t{\text}

\DeclareMathOperator{\per}{per}

\def\1{{\bf 1}}

\def\pmod #1{\ ({\rm{mod}}\ #1)}

\def\<{\langle}
\def\>{\rangle}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\Fp}{\mathbb F_p}
\newcommand{\Fpx}{\mathbb F_p^{\times}}
\newcommand{\des}{\operatorname{des}}
\newcommand{\cdes}{\operatorname{cdes}}
\newcommand{\asc}{\operatorname{asc}}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\PiTwo}{\Pi_{\geq 2}}
\newcommand{\Mcal}{\mathcal M}
\newcommand{\Ccal}{\mathcal C}

\makeatletter
\@namedef{subjclassname@2020}{%
	\textup{2020} Mathematics Subject Classification}
\makeatother

\begin{document}
	\title[Proofs of Two Permanent Congruences]{Proofs of Two Permanent Congruences}
	\author{Bo Jiang}
	\address {(Bo Jiang) School of Mathematics, Nanjing
		University, Nanjing 210093, People's Republic of China}
	\email{bjiang@smail.nju.edu.cn}
	
	\author{Han Wang}
	\address {(Han Wang, corresponding author) School of Mathematics, Nanjing
		University, Nanjing 210093, People's Republic of China}
	\email{hWang@smail.nju.edu.cn}
	
	\keywords{Permanents, congruences, derangements, Euler numbers}
	\subjclass[2020]{Primary 15A15, 11A07; Secondary 11B68, 15A18}
	\thanks{Supported by the National Natural Science Foundation of China (grant no. 11971222).}
	\begin{abstract}
		We prove two congruences conjectured by Z.-W. Sun for permutations
		weighted by the factors $(x+y)/(x-y)$. For a positive integer $n$, let $S_n$ be the symmetric group on
		$\{1,\ldots,n\}$ and let $D(n)$ be the set of all derangements in $S_n$. For an odd prime $p$, we prove that
		$$
		\sum_{\tau\in D(p-1)}
		\prod_{j=1}^{p-1}\frac{j+\tau(j)}{j-\tau(j)}
		\equiv 1-2\left(\frac{-1}{p}\right)\pmod p$$
		and
		$$\sum_{\tau\in S_p}
		\prod_{\substack{1\leq j\leq p\\\tau(j)\ne j}}
		\frac{j+\tau(j)}{j-\tau(j)}
		\equiv 1-\left(\frac{-1}{p}\right)\pmod p,$$
		where $\left(\frac{\cdot}{p}\right)$ denotes the Legendre symbol.
	\end{abstract}
	\maketitle
	
	\section{Introduction}
	\setcounter{lemma}{0}
	\setcounter{theorem}{0}
	\setcounter{equation}{0}
	\setcounter{conjecture}{0}
	\setcounter{remark}{0}
	\setcounter{corollary}{0}
	
	For a positive integer $n$, let $S_n$ be the symmetric group on
	$\{1,\ldots,n\}$ and let $D(n)$ be the set of all derangements in $S_n$, that is
	$$D(n)=\{\tau\in S_n:\forall j=1,2,\dots,n,\tau(j)\neq j\}.$$
	The permanent of an $n\times n$ matrix $A=(a_{ij})$ is
	$$\per A=\sum_{\sigma\in S_n}\prod_{i=1}^n a_{i,\sigma(i)}.$$
	
	Z.-W. Sun in \cite{Sun2024} proposed several conjectures concerning determinants
	and permanents over residue classes modulo a prime. We consider two
	of his sums in which a permutation sending $x$ to $y\ne x$ contributes
	a factor $(x+y)/(x-y)$. Y. Yang and Y. Zhang in \cite{YZ} proved Conjecture 4.8(ii)
	and the second congruence in Conjecture 4.10 of \cite{Sun2024}.
	
	Let $\Fp$ be the field of $p$ elements 
	and $\left(\frac{\cdot}{p}\right)$ denote the Legendre symbol. Now we state our main results.
	
	\begin{theorem}\label{Thm1}
		Let $p$ be an odd prime and let $D(p-1)$ denote the set of all derangements
		of $\{1,2,\ldots,p-1\}$. Then
		\begin{equation}\label{thm1,congruence}
			\sum_{\tau\in D(p-1)}
			\prod_{j=1}^{p-1}\frac{j+\tau(j)}{j-\tau(j)}
			\equiv 1-2\left(\frac{-1}{p}\right)\pmod p.
		\end{equation}
	\end{theorem}
	
	\begin{theorem}\label{Thm2}
		Let $p$ be an odd prime. Let $A$ be indexed by $\Fp$, with $A_{x,x}=0$
		and $A_{x,y}=(x+y)/(x-y)$ for $x\ne y$. Then
		$$\per(I_p+tA)=1-\left(\frac{-1}{p}\right)t^{p-1}
		\quad\text{in }\Fp[t].$$
		Equivalently, $\per(zI_p+A)=z^p-\left(\frac{-1}{p}\right)z$.
		In particular,
		\begin{equation}\label{eq:main}
			\sum_{\tau\in S_p}
			\prod_{\substack{1\leq j\leq p\\\tau(j)\ne j}}
			\frac{j+\tau(j)}{j-\tau(j)}
			\equiv 1-\left(\frac{-1}{p}\right)\pmod p.
		\end{equation}
	\end{theorem}
	
	Equations \eqref{thm1,congruence} and \eqref{eq:main} establish
	Conjecture~4.8(i) and the first congruence in Conjecture~4.10
	of \cite{Sun2024}, respectively. The polynomial identity in
	Theorem~\ref{Thm2} also determines the sum for each possible number
	of moved points.
	
	The proofs share a cancellation identity for cycles of length at least
	three (Lemma~\ref{lem:ell-cycle}). In Section 2, we express a permanent
	on an arbitrary set of distinct indeterminates as a sum over matchings
	weighted by Euler numbers. Specializing to $\Fpx$ leaves only the
	empty matching and the sum over perfect matchings. In Section~3 we
	use translations of $\Fp$ to reduce the polynomial evaluation to a
	permanent on $\Fpx$, which we compute using the same cycle identity.
	
	\section{Proof of Theorem \ref{Thm1}}
	\setcounter{lemma}{0}
	\setcounter{theorem}{0}
	\setcounter{equation}{0}
	\setcounter{conjecture}{0}
	\setcounter{remark}{0}
	\setcounter{corollary}{0}
	
	Put $m=p-1$, and write
	$$\chi=\left(\frac{-1}{p}\right)=(-1)^{m/2}.$$
	
	For a square matrix $M=(M_{x,y})_{x,y\in X}$ indexed by a finite set $X$, its
	permanent is
	$$\per(M)=\sum_{\sigma\in S_X}\prod_{x\in X}M_{x,\sigma(x)}.$$
	
	We work over $\mathbb Q$ for rational function identities and formal
	exponential generating functions. We reduce the resulting identities
	modulo $p$ after clearing denominators, specializing only where the
	denominators are nonzero. We identify $\{1,\ldots,p-1\}$ with $\Fpx$.
	For distinct indeterminates $x,y$, set
	
	$$b(x,y)=\frac{x+y}{x-y},\qquad
	\ell(x,y)=\frac{x}{x-y},\qquad
	w(x,y)=\frac{xy}{(x-y)^2}.$$
	
	We use the Eulerian polynomial convention
	$$A_n(q)=\sum_{\pi\in S_n}q^{\des(\pi)},\qquad A_0(q)=1,$$
	where $\des(\pi)$ is the number of ordinary descents of $\pi$. The Euler
	numbers $E_n$ are defined by
	$$\sech z=\frac{1}{\cosh z}
	=\sum_{n\geq 0}E_n\frac{z^n}{n!}.$$
	This is the standard signed convention for Euler numbers; see
	\cite[Eq.~(24.2.6)]{DLMF}.
	
	\begin{lemma}[Cycle sums for $b(x,y)$]\label{lem:b-cycle}
		Let $r\geq 3$, and let $x_1,\ldots,x_r$ be distinct indeterminates. Define
		$$C_r(x_1,\ldots,x_r)
		=\sum_{\gamma\in\Ccal_r}\prod_{i=1}^r b(x_i,x_{\gamma(i)}),$$
		where $\Ccal_r$ is the set of directed $r$-cycles on $\{1,\ldots,r\}$. Then
		$C_r$ is independent of $x_1,\ldots,x_r$. If its constant value is denoted by
		$c_r$, and we put $c_2=-1$, then
		\begin{equation}\label{logcoshz}
			\sum_{r\geq 2}c_r\frac{z^r}{r!}=-\log(\cosh z).
		\end{equation}
		In particular, $c_r=0$ for odd $r$.
	\end{lemma}
	
	\begin{proof}
		We first prove that $C_r$ is constant. Regard it as a rational function of
		$x_r$, with $x_1,\ldots,x_{r-1}$ fixed. Its only possible finite poles are at
		$x_r=x_i$ for $i<r$. Terms for which $i$ and $r$ are not adjacent in the
		directed cycle are regular at $x_r=x_i$.
		
		The terms in which $i$ and $r$ are adjacent occur in pairs, obtained by
		interchanging the adjacent letters $i$ and $r$ in the cyclic word. The
		potentially singular factors in such a pair have the form
		$$b(x_a,x_i)b(x_i,x_r)b(x_r,x_b)
		\quad\hbox{and}\quad
		b(x_a,x_r)b(x_r,x_i)b(x_i,x_b),$$
		multiplied by the same product of factors that are regular at $x_r=x_i$.
		Since
		$$b(x_r,x_i)=-b(x_i,x_r),\qquad
		b(x_a,x_r)\longrightarrow b(x_a,x_i),\qquad
		b(x_r,x_b)\longrightarrow b(x_i,x_b)
		\quad (x_r\to x_i),$$
		the principal parts of the two terms cancel. Thus every possible finite pole
		is removable. Moreover, $C_r$ is bounded as $x_r\to\infty$, since each factor
		involving $x_r$ has a finite limit. Thus $C_r$ is independent of $x_r$ and, by symmetry, of every variable.
		
		To determine this constant, put $x_i=T^i$ and let $T\to\infty$. Then
		\begin{equation*}
			b(T^i,T^j)\longrightarrow
			\begin{cases}
				-1,&i<j,\\
				1,&i>j.
			\end{cases}
		\end{equation*}
		
		Consequently,
		\begin{equation}\label{cr,asc}
			c_r=\sum_{\gamma\in\Ccal_r}(-1)^{\asc(\gamma)},
		\end{equation}
		where $\asc(\gamma)$ is the number of directed edges $i\to\gamma(i)$ with
		$i<\gamma(i)$.
		
		For a word $\pi\in S_r$, let $\cdes(\pi)$ count descents including
		the comparison of its last letter with its first. We use the cyclic
		Eulerian identity (see also \cite[Proposition 1.1]{Petersen2005})
		
		\begin{equation}\label{cdes,rqAq}
			\sum_{\pi\in S_r}q^{\cdes(\pi)}=rqA_{r-1}(q).
		\end{equation}
		
		Indeed, each rotation class has $r$ words and a unique representative
		$(r,\pi_1,\ldots,\pi_{r-1})$. It has $1+\des(\pi)$ cyclic descents,
		which proves \eqref{cdes,rqAq}. The same representative describes a
		unique directed cycle with $1+\asc(\pi)$ ascents. Reversal of the word
		$\pi$ exchanges ascents and descents, so
		
		\begin{equation}\label{asc,qAq}
			\sum_{\gamma\in\Ccal_r}q^{\asc(\gamma)}=q A_{r-1}(q).
		\end{equation}
		
		Combining \eqref{cr,asc} with \eqref{asc,qAq} at $q=-1$, we obtain
		\begin{equation}\label{cr,A,-1}
			c_r=-A_{r-1}(-1).
		\end{equation}
		This also gives $c_2=-1$.
		
		For completeness, we recall how the exponential generating function of the
		Eulerian polynomials follows from Worpitzky's identity. In the present
		convention, its power-sum form is
		\begin{equation}
			A_n(q)=(1-q)^{n+1}\sum_{j\geq0}(j+1)^nq^j;
		\end{equation}
		for example, \cite[p.~242]{Comtet1974}. Therefore
		\begin{align*}
			\sum_{n\geq0}A_n(q)\frac{z^n}{n!}
			&= (1-q)\sum_{j\geq0}q^j
			\sum_{n\geq0}\frac{((j+1)(1-q)z)^n}{n!}\\
			&= (1-q)\sum_{j\geq0}q^j e^{(j+1)(1-q)z}\\
			&=\frac{1-q}{e^{(q-1)z}-q}.
		\end{align*}
		At $q=-1$, this becomes
		$$\sum_{n\geq0}A_n(-1)\frac{z^n}{n!}
		=\frac{2}{e^{-2z}+1}=e^z\sech z.$$
		Using \eqref{cr,A,-1}, we get
		\begin{align*}
			\frac{d}{dz}\left(\sum_{r\geq2}c_r\frac{z^r}{r!}\right)
			&=-\sum_{n\geq1}A_n(-1)\frac{z^n}{n!}\\
			&=-(e^z\sech z-1)\\
			&=-\tanh z.
		\end{align*}
		Both sides of \eqref{logcoshz} have zero constant term after integration, so \eqref{logcoshz} follows.
		Since $-\log(\cosh z)$ is an even power series, $c_r=0$ for odd $r$.
	\end{proof}
	\begin{remark}
		Writing $z/(e^z-1)=\sum_{n\ge0}B_n z^n/n!$, we obtain
		$$c_{2n}=-\frac{2^{2n}(2^{2n}-1)}{2n}B_{2n}\qquad(n\ge1)$$
		by differentiating \eqref{logcoshz} and using
		$\tanh z=2\coth(2z)-\coth z$.
	\end{remark}
	\begin{lemma}[Cycle sums for $\ell(x,y)$]\label{lem:ell-cycle}
		For every $r\geq3$ and every set of distinct indeterminates
		$x_1,\ldots,x_r$, one has
		\begin{equation}
			\sum_{\gamma\in\Ccal_r}
			\prod_{i=1}^r\ell(x_i,x_{\gamma(i)})=0.
		\end{equation}
	\end{lemma}
	
	\begin{proof}
		The same pole-cancellation argument as in Lemma~\ref{lem:b-cycle} shows
		that the left-hand side is constant as a rational function of $x_r$. Indeed,
		when two adjacent letters $i,r$ are interchanged, the factors
		$\ell(x_i,x_r)$ and $\ell(x_r,x_i)$ have opposite residues at $x_r=x_i$,
		while all other relevant factors have the same limits. Thus all possible
		finite poles cancel.
		
		Now let $x_r\to\infty$. Every directed $r$-cycle contains an edge
		$a\to r$, and the corresponding factor satisfies
		$$\ell(x_a,x_r)=\frac{x_a}{x_a-x_r}\longrightarrow0.$$
		All other factors have finite limits. Hence the cycle sum tends to zero.
		Since it is constant, it must be identically zero.
	\end{proof}
	
	\begin{lemma}[A matching sum on $\Fpx$]\label{lem:matching}
		For $0\leq k\leq m/2$, let $\Mcal_k(\Fpx)$ be the set of all $k$-matchings
		of the complete graph on $\Fpx$, and put
		$$J_k=\sum_{M\in\Mcal_k(\Fpx)}
		\prod_{\{x,y\}\in M}\frac{xy}{(x-y)^2}.$$
		Then, in $\Fp$,
		\begin{equation}\label{Jk}
			J_0=1,\qquad J_k=0\ (1\leq k<m/2),\qquad J_{m/2}=-1.
		\end{equation}
		Moreover, the matrix $L$ with zero diagonal and entries
		$L_{x,y}=\ell(x,y)$ for $x\ne y$ satisfies $\det(zI+L)=z^m-1$.
	\end{lemma}
	
	\begin{proof}
		Let $L=(L_{x,y})_{x,y\in\Fpx}$ be the $m\times m$ matrix
		$$L_{x,y}=\begin{cases}
			0,&x=y,\\
			\displaystyle\frac{x}{x-y},&x\ne y.
		\end{cases}$$
		By Lemma~\ref{lem:ell-cycle}, the sum of the weights of all directed cycles
		of length at least $3$ in any fixed set of indices is zero. Thus, in the
		cycle expansion of $\det(zI+L)$, only fixed points and transpositions
		contribute. A fixed point contributes $z$, while a transposition on
		$\{x,y\}$ contributes
		$$-L_{x,y}L_{y,x}=-\frac{x}{x-y}\frac{y}{y-x}=\frac{xy}{(x-y)^2}.$$
		It follows that
		\begin{equation}\label{det,zI+L}
			\det(zI+L)=\sum_{k=0}^{m/2}J_kz^{m-2k}.
		\end{equation}
		
		We compute this determinant by finding all eigenvalues of $L$. For
		$0\leq a\leq p-2$, let
		$$v_a=(x^a)_{x\in\Fpx}.$$
		For $x\in\Fpx$, substituting $y=xt$ gives
		\begin{equation*}
			(Lv_a)(x)
			=\sum_{\substack{y\in\Fpx\\y\ne x}}\frac{x}{x-y}y^a=x^a\sum_{\substack{t\in\Fpx\\t\ne1}}\frac{t^a}{1-t}.
		\end{equation*}
		If $a=0$, the substitution $u=1-t$ yields
		$$
		\sum_{\substack{t\in\Fpx\\t\ne1}}\frac{1}{1-t}
		=\sum_{u\in\Fp\setminus\{0,1\}}\frac1u=-1.
		$$
		If $1\leq a\leq p-2$, use
		$$
		\frac{t^a}{1-t}
		=\frac1{1-t}-(1+t+\cdots+t^{a-1}).
		$$
		The elementary power sums over $\Fpx\setminus\{1\}$ are
		$$
		\sum_{t\in\Fpx\setminus\{1\}}1=p-2=-2,
		\qquad
		\sum_{t\in\Fpx\setminus\{1\}}t^j=-1
		\quad(1\leq j\leq p-2).
		$$
		Consequently,
		$$
		\sum_{\substack{t\in\Fpx\\t\ne1}}\frac{t^a}{1-t}
		=-1-\bigl(-2-(a-1)\bigr)=a.
		$$
		Thus
		$$
		Lv_0=-v_0,\qquad Lv_a=av_a\quad(1\leq a\leq p-2).
		$$
		The vectors $v_0,\ldots,v_{p-2}$ form a basis, since their coordinate
		matrix is a Vandermonde matrix on the distinct elements of $\Fpx$. Hence
		the eigenvalues of $L$ are
		$$
		-1,1,2,\ldots,p-2,
		$$
		which are precisely the nonzero elements of $\Fp$. Therefore
		\begin{align*}
			\det(zI+L)
			&=(z-1)\prod_{a=1}^{p-2}(z+a)\\
			&=\prod_{u\in\Fpx}(z-u)\\
			&=z^{p-1}-1=z^m-1.
		\end{align*}
		Comparing coefficients with \eqref{det,zI+L} proves \eqref{Jk}.
	\end{proof}
	
	\begin{lemma}[The constant-block sum and Euler numbers]\label{lem:constant-block}
		For $n\geq0$, let $[n]=\{1,\ldots,n\}$, with $[0]=\varnothing$, and let
		$\PiTwo([n])$ denote the set of partitions of $[n]$ into blocks of size at
		least $2$. Define
		$$T_n=\sum_{\pi\in\PiTwo([n])}\prod_{U\in\pi}c_{|U|},
		\qquad T_0=1.$$
		Then
		\begin{equation}\label{Tn,En}
			T_n=E_n\quad(n\geq0).
		\end{equation}
	\end{lemma}
	
	\begin{proof}
		Fix nonnegative integers $k_2,\ldots,k_n$ satisfying
		$$2k_2+3k_3+\cdots+nk_n=n.$$
		The number of partitions of an $n$-element labelled set having exactly
		$k_r$ blocks of size $r$ for each $r$ is
		$$\frac{n!}{\displaystyle\prod_{r=2}^n(r!)^{k_r}k_r!}.$$
		Each such partition has weight $\prod_{r=2}^n c_r^{k_r}$. It follows that
		\begin{equation*}
			\frac{T_n}{n!}
			=\sum_{\substack{k_2,\ldots,k_n\geq0\\
					2k_2+\cdots+nk_n=n}}
			\prod_{r=2}^n\frac1{k_r!}
			\left(\frac{c_r}{r!}\right)^{k_r}.
		\end{equation*}
		Summing over $n$ and using the product of exponential series gives
		\begin{align*}
			\sum_{n\geq0}T_n\frac{z^n}{n!}
			&=\prod_{r\geq2}
			\left(\sum_{k_r\geq0}
			\frac1{k_r!}\left(\frac{c_rz^r}{r!}\right)^{k_r}\right)=\exp\left(\sum_{r\geq2}c_r\frac{z^r}{r!}\right)\\
			&=\exp\left(-\log(\cosh z)\right)=\sech z\\
			&=\sum_{n\geq0}E_n\frac{z^n}{n!},
		\end{align*}
		where Lemma~\ref{lem:b-cycle} was used in the third equality. Comparing
		coefficients proves \eqref{Tn,En}.
	\end{proof}
	
	\begin{lemma}[Permanent--Euler number identity]\label{lem:per-euler}
		Let $X$ consist of $n$ distinct indeterminates. Define
		$$J_k(X)=\sum_{M\in\Mcal_k(X)}\prod_{\{x,y\}\in M}w(x,y),$$
		where $\Mcal_k(X)$ is the set of $k$-matchings on $X$.
		Let $B=(B_{x,y})_{x,y\in X}$ be given by
		$$B_{x,y}=\begin{cases}
			0,&x=y,\\
			\displaystyle\frac{x+y}{x-y},&x\ne y.
		\end{cases}$$
		Then
		\begin{equation}\label{perB,sum}
			\per(B)=\sum_{k=0}^{\lfloor n/2\rfloor}(-4)^kJ_k(X)E_{n-2k}.
		\end{equation}
		In particular, for $X=\Fpx$ we have in $\Fp$
		\begin{equation}\label{perB,Em}
			\per(B)=E_m-(-4)^{m/2}=E_m-\chi.
		\end{equation}
	\end{lemma}
	
	\begin{proof}
		For a subset $T\subseteq X$ with $|T|\geq2$, let
		$$C(T)=\sum_{\gamma\in\Ccal(T)}\prod_{x\in T}B_{x,\gamma(x)},$$
		where $\Ccal(T)$ denotes the directed cycles on $T$.
		
		Every permutation with no fixed points has a unique decomposition into
		disjoint cycles, all of length at least $2$. Grouping the terms in the
		permanent according to the supports of these cycles gives
		\begin{equation}\label{perB,CT}
			\per(B)=\sum_{\pi\in\PiTwo( X)}\prod_{T\in\pi}C(T),
		\end{equation}
		where $\PiTwo( X)$ denotes the set of partitions of $ X$ into blocks
		of size at least $2$.
		
		If $|T|=r\geq3$, Lemma~\ref{lem:b-cycle} gives
		$$C(T)=c_r.$$
		If $T=\{x,y\}$, there is only one directed $2$-cycle, and
		\begin{align*}
			C(\{x,y\})
			&=B_{x,y}B_{y,x}
			=-\frac{(x+y)^2}{(x-y)^2}\\
			&=-1-4\frac{xy}{(x-y)^2}
			=c_2-4w(x,y).
		\end{align*}
		Thus the only nonconstant block weights in \eqref{perB,CT} arise from the two-element
		blocks.
		
		Expand the product of the factors $c_2-4w(x,y)$ over all two-element blocks
		in \eqref{perB,CT}. Consider a term in this expansion in which the correction term
		$-4w(x,y)$ is selected for exactly $k$ two-element blocks. Those $k$ pairs
		are pairwise disjoint, so they form a $k$-matching
		$M\in\Mcal_k( X)$. Their combined contribution is
		$$(-4)^k\prod_{\{x,y\}\in M}w(x,y).$$
		Once $M$ is fixed, the remaining $n-2k$ elements can be partitioned into
		blocks of size at least $2$, and every remaining block has its constant
		weight $c_{|T|}$. By Lemma~\ref{lem:constant-block}, the sum of these
		remaining weights is exactly $T_{n-2k}=E_{n-2k}$. Therefore, for a fixed
		matching $M$, the total contribution of all terms selecting precisely its
		edges as correction terms is
		$$(-4)^k\left(\prod_{\{x,y\}\in M}w(x,y)\right)E_{n-2k}.$$
		Summing over the matchings proves \eqref{perB,sum}.
		For $X=\Fpx$ all differences in the denominators are units, so the
		identity specializes modulo $p$ with $n=m$ and $J_k(X)=J_k$.
		Lemma~\ref{lem:matching} shows that all terms vanish
		
		except those for $k=0$ and $k=m/2$. Since $E_0=1$ and $J_{m/2}=-1$,
		$$\per(B)=E_m+(-4)^{m/2}(-1)=E_m-(-4)^{m/2}.$$
		By Fermat's little theorem,
		$$(-4)^{m/2}=(-1)^{m/2}2^{p-1}
		\equiv(-1)^{m/2}=\chi\pmod p,$$
		which proves \eqref{perB,Em}.
	\end{proof}
	
	\begin{lemma}[Euler number congruence]\label{lem:euler-congruence}
		For every odd prime $p$, with $m=p-1$ and
		$\chi=(-1)^{m/2}$, one has
		\begin{equation}\label{Ep-1,modp}
			E_{p-1}\equiv1-\chi\pmod p.
		\end{equation}
	\end{lemma}
	
	\begin{proof}
		The defining generating function for the Euler numbers gives
		$$\sech z=\sum_{n\geq0}E_n\frac{z^n}{n!}.$$
		Since $p$ is odd, the finite geometric-series identity yields
		\begin{equation}
			\sum_{j=0}^{p-1}(-1)^je^{(2j+1)z}
			=e^z\sum_{j=0}^{p-1}(-e^{2z})^j=e^z\frac{1+e^{2pz}}{1+e^{2z}}=\frac{1+e^{2pz}}{2\cosh z}.
			\label{sum,1+e2pz,coshz}
		\end{equation}
		Comparing the coefficients of $z^m/m!$ in \eqref{sum,1+e2pz,coshz}, we obtain
		$$\sum_{j=0}^{p-1}(-1)^j(2j+1)^m
		=E_m+\frac12\sum_{r=1}^{m}
		\binom mr(2p)^rE_{m-r}.$$
		Every term in the sum on the right after $E_m$ is divisible by $p$.
		Consequently,
		$$E_m\equiv\sum_{j=0}^{p-1}(-1)^j(2j+1)^{p-1}\pmod p.$$
		By Fermat's little theorem, $(2j+1)^{p-1}\equiv1\pmod p$ unless
		$j=(p-1)/2$, in which case $2j+1=p$ and the term is zero modulo $p$.
		Since $\sum_{j=0}^{p-1}(-1)^j=1$, it follows that
		$$E_{p-1}\equiv1-(-1)^{(p-1)/2}=1-\chi\pmod p,$$
		as required.
	\end{proof}
	
	\noindent{\it Proof of Theorem \ref{Thm1}}.
	Index the rows and columns of $B$ by $\Fpx$. Since $B_{x,x}=0$, every
	nonzero term in its permanent corresponds to a permutation with no fixed
	points. Identifying $\{1,\ldots,p-1\}$ with $\Fpx$, we therefore have
	$$\per(B)=
	\sum_{\tau\in D(p-1)}
	\prod_{j=1}^{p-1}\frac{j+\tau(j)}{j-\tau(j)}.$$
	By Lemma \ref{lem:per-euler} and Lemma \ref{lem:euler-congruence},
	$$\per(B)\equiv E_{p-1}-\chi
	\equiv (1-\chi)-\chi
	=1-2\chi\pmod p.$$
	Recalling that $\chi=\left(\frac{-1}{p}\right)$, we can prove Theorem $\ref{Thm1}$.
	\qed
	
	\section{Proof of Theorem \ref{Thm2}}
	\setcounter{lemma}{0}
	\setcounter{theorem}{0}
	\setcounter{equation}{0}
	\setcounter{conjecture}{0}
	\setcounter{remark}{0}
	\setcounter{corollary}{0}
	
	\noindent{\it Proof of Theorem \ref{Thm2}}.
	Identify $\{1,\ldots,p\}$ with $\Fp$, sending $p$ to $0$. Define the
	$p\times p$ matrix $A=(A_{x,y})_{x,y\in\Fp}$ by
	$$A_{x,y}=\begin{cases}
		0,&x=y,\\
		\dfrac{x+y}{x-y},&x\ne y.
	\end{cases}$$
	Then the sum in the theorem is $\per(I+A)$. We prove the stronger
	polynomial identity
	$$\per(I+tA)=1-\chi t^{p-1}\qquad\text{in }\Fp[t].$$
	
	Write
	$$\per(I+tA)=\sum_{r=0}^{p}\alpha_rt^r.$$
	The coefficient $\alpha_r$ is the sum of $\per(A_S)$ over all $r$-subsets
	$S\subseteq\Fp$, where $A_S$ is the principal submatrix indexed by $S$.
	
	First suppose $1\leq r\leq p-2$. Fix an $r$-subset $S$ and a derangement
	$\sigma$ of $S$. Translate $S$ by $a\in\Fp$. The weight of the translated
	permutation is
	$$W(a)=\prod_{x\in S}\frac{x+\sigma(x)+2a}{x-\sigma(x)}.$$
	This is a polynomial in $a$ of degree at most $r\leq p-2$, so
	$$\sum_{a\in\Fp}W(a)=0.$$
	The additive translation action on $r$-subsets is free for
	$1\leq r\leq p-1$, so each translation orbit contributes $0$. Hence
	$$\alpha_r=0\qquad(1\leq r\leq p-2).$$
	
	Next, $\alpha_p=\per(A)=0$. Indeed, $A$ is skew-symmetric. Pair every
	fixed-point-free permutation $\sigma$ of $\Fp$ with $\sigma^{-1}$. Since
	$p$ is odd, there is no fixed-point-free involution on $\Fp$. Also,
	$$\prod_{x\in\Fp}A_{x,\sigma^{-1}(x)}
	=\prod_{x\in\Fp}A_{\sigma(x),x}
	=(-1)^p\prod_{x\in\Fp}A_{x,\sigma(x)}
	=-\prod_{x\in\Fp}A_{x,\sigma(x)}.$$
	Thus the terms cancel in pairs.
	
	It remains to compute $\alpha_{p-1}$. Every $(p-1)$-subset of $\Fp$ is
	$a+\Fp^\times$ for a unique $a\in\Fp$. Therefore
	$$\alpha_{p-1}
	=\sum_{a\in\Fp}\sum_{\sigma\in D(\Fp^\times)}
	\prod_{x\in\Fp^\times}
	\frac{x+\sigma(x)+2a}{x-\sigma(x)},$$
	where $D(\Fp^\times)$ denotes the set of derangements of $\Fp^\times$.
	For fixed $\sigma$, the inner product is a polynomial in $a$ of degree
	$m=p-1$. Its leading coefficient is
	$$\frac{2^m}{\prod_{x\in\Fp^\times}(x-\sigma(x))}
	=\frac{1}{\prod_{x\in\Fp^\times}(x-\sigma(x))},$$
	since $2^m=1$ in $\Fp$. As $\sum_{a\in\Fp}a^m=-1$ and all lower
	power sums vanish, it follows that
	$$\alpha_{p-1}
	=-\sum_{\sigma\in D(\Fp^\times)}
	\prod_{x\in\Fp^\times}\frac{1}{x-\sigma(x)}.$$
	
	We now evaluate the last permanent. Let $K=(K_{x,y})_{x,y\in\Fp^\times}$ be
	$$K_{x,y}=\begin{cases}
		0,&x=y,\\
		\dfrac{1}{x-y},&x\ne y.
	\end{cases}$$
	We claim that $\per(K)=\chi$. Indeed, the cycle sums of $K$ of length at
	least $3$ vanish, because $K_{x,y}=x^{-1}\ell(x,y)$ and
	Lemma~\ref{lem:ell-cycle} applies. Therefore, in the cycle expansions of
	$\det(zI+K)$ and $\per(zI+K)$, only fixed points and transpositions
	survive. For one transposition $\{x,y\}$,
	$$K_{x,y}K_{y,x}=-\frac{1}{(x-y)^2},$$
	while the determinant has the additional sign $-1$. Hence, if
	$$\det(zI+K)=\sum_{k=0}^{m/2}d_k z^{m-2k},$$
	then
	$$\per(zI+K)=\sum_{k=0}^{m/2}(-1)^k d_k z^{m-2k}.$$
	
	We compute $\det(zI+K)$. For $a\in\Fp^\times$, multiplication by $a$
	permutes the rows and columns, and
	$$K_{ax,ay}=a^{-1}K_{x,y}.$$
	Thus
	$$\det(zI+K)=\det(zI+a^{-1}K)=\det(azI+K),$$
	where the last equality uses $a^m=1$. Hence $\det(zI+K)$ is invariant
	under $z\mapsto az$ for all $a\in\Fp^\times$. Since its degree is $m$,
	it has the form
	$$\det(zI+K)=z^m+\det K.$$
	
	To find $\det K$, let $D=\operatorname{diag}(x)_{x\in\Fp^\times}$.
	Then $DK=L$, where $L$ is the matrix with entries
	$$L_{x,y}=\begin{cases}
		0,&x=y,\\
		\dfrac{x}{x-y},&x\ne y.
	\end{cases}$$
	By Lemma~\ref{lem:matching}, we have
	$$\det L=(-1)(p-2)!\equiv -1\pmod p.$$
	Also, $\det D=\prod_{x\in\Fp^\times}x=-1$. Therefore
	$$\det K=\frac{\det L}{\det D}=1,$$
	so
	$$\det(zI+K)=z^m+1.$$
	It follows from the determinant-permanent relation above that
	$$\per(zI+K)=z^m+(-1)^{m/2}=z^m+\chi.$$
	Putting $z=0$ gives $\per(K)=\chi$. Consequently,
	$$\alpha_{p-1}=-\per(K)=-\chi.$$
	
	We have shown that all coefficients of $\per(I+tA)$ vanish except the
	constant coefficient and the $t^{p-1}$ coefficient. Therefore
	$$\per(I+tA)=1-\chi t^{p-1}.$$
	Multiplying by $z^p$ after substituting $t=z^{-1}$ gives
	$\per(zI_p+A)=z^p-\chi z$. Setting $t=1$ in the original identity gives
	$$\per(I+A)=1-\chi=1-(-1)^{(p-1)/2},$$
	which is the desired congruence.
	\qed
	
	\medskip
	\noindent{\bf Declaration of Interests}. There are no competing interests to declare.

\end{document}